\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage{booktabs,array,tabularx}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{ink}{HTML}{173E62}
\definecolor{teal}{HTML}{006D67}
\definecolor{rust}{HTML}{B44524}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,pdfstartview=FitH]{hyperref}
\newcommand{\paperauthor}{Rishikesh Gajjala}
\newcommand{\papertitle}{Negami's planar cover conjecture}
\hypersetup{pdftitle={\papertitle},pdfauthor={\paperauthor},
  pdfsubject={Finite planar covers and embeddings in the projective plane},
  pdfkeywords={graph covers, planar graphs, projective plane, graph embeddings, computer-assisted proof}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{reduction}{Reduction}
\newcommand{\oct}{K_{1,2,2,2}}
\newcommand{\lab}{\Lambda}

\newcommand{\repo}[1]{\href{https://github.com/rishigajjala/negami-planar-cover/tree/e5c63b139a140297bc84a17cf26479d5890ae75d}{#1}}
\newcommand{\guide}[1]{\href{https://github.com/rishigajjala/negami-planar-cover/blob/e5c63b139a140297bc84a17cf26479d5890ae75d/VERIFICATION.md}{#1}}
\newcommand{\leanrepo}[1]{\href{https://github.com/rishigajjala/negami-planar-cover/blob/e5c63b139a140297bc84a17cf26479d5890ae75d/formal/README.md}{#1}}
\setlist{leftmargin=*,topsep=5pt,itemsep=3pt,parsep=0pt}
\tikzset{edge/.style={draw=black!82,line width=.75pt,line cap=round,line join=round},
  port/.style={draw=teal,line width=1.7pt,line cap=round},
  marksite/.style={circle,fill=rust,inner sep=0pt,minimum size=4.6pt},
  point/.style={circle,fill=black!88,inner sep=0pt,minimum size=4pt},
  labelnode/.style={circle,draw=black!80,fill=white,minimum size=12.3pt,inner sep=0pt,font=\footnotesize},
  direction/.style={teal,line width=1pt,-{Stealth[length=4.6pt,width=4.5pt]}}}

\begin{document}
\begin{center}
{\LARGE\bfseries \papertitle\par}
\vspace{1.1em}
{\large\paperauthor\par}
\vspace{.3em}
Pramaana Labs
\end{center}

\begin{abstract}
We prove that a finite connected graph admits a finite planar cover if and only if it embeds in the projective plane. By a reduction of Archdeacon, Fellows, Hlin\v{e}n\'y and Negami, it suffices to exclude a finite planar cover of the octahedron with one additional vertex adjacent to all six vertices. We give a computer-assisted proof for this graph. The computation checks a finite set of inequalities independent of the number of sheets.
\end{abstract}

\section{Introduction}\label{sec:intro}

All graphs in the statement are finite and simple. A \emph{cover} of a connected graph \(B\) is a graph \(G\) together with a surjection \(\pi\colon V(G)\to V(B)\) that maps the neighbors of each vertex bijectively onto the neighbors of its image. Over each edge of \(B\) the edges of \(G\) form a perfect matching between the two corresponding fibers. Hence all fibers have the same size, called the \emph{fold} of the cover. Every connected component of \(G\) is itself a cover of \(B\).

If \(B\) embeds in the projective plane, its inverse image under the double covering of the projective plane by the sphere is a planar cover of \(B\). Negami~\cite{negami88} proved the converse for regular covers and conjectured that it holds for arbitrary finite covers. We prove his conjecture.

\begin{theorem}\label{thm:negami}
A finite connected graph has a finite planar cover if and only if it embeds in the projective plane.
\end{theorem}

Let \(K=\oct\). We use the following reduction, stated in this form by Negami~\cite[Theorem~3]{negami05}. See also Hlin\v{e}n\'y~\cite[Theorem~2 and the paragraph following it]{hlineny}.

\begin{reduction}[Archdeacon, Fellows, Hlin\v{e}n\'y and Negami]
If \(K\) has no finite planar cover, then Theorem~\ref{thm:negami} holds.
\end{reduction}

The graph \(K\) consists of the octahedron and a vertex \(P\), called the \emph{apex}, adjacent to its six vertices. Annor, Nikolayevsky and Payne~\cite{annor25} excluded planar covers of \(K\) of fold less than \(14\). They also excluded planar covers in which the closed neighborhood of every vertex over \(P\) induces a wheel~\cite[Theorem~4]{annor26}. We prove the following result without any restriction on the fold or on these neighborhoods.

\begin{theorem}\label{thm:oct}
The graph \(\oct\) has no finite planar cover.
\end{theorem}

\subsection*{Proof of Theorem~\ref{thm:oct} in brief}

Suppose there is a finite planar cover of \(K\). Delete all vertices over \(P\) and mark the positions of the deleted edges in the cyclic orders at their other endpoints. Each remaining component covers the octahedron. Choose an innermost component and consider a bounded face. Each deleted vertex in the face accounts for six marks on its boundary, one for each vertex of the octahedron. The six edges to these marks form a star in the face. Planarity implies that the groups of six marks form a noncrossing partition.

Contracting patches of triangular faces gives a connected plane multigraph \(M\) of degrees three and four. Each corner of \(M\) records a sequence of vertices and marks on the original boundary. We assign weights to the corners and to the two sides of each edge. For some \(D>0\), the sum of the face weights is at most
\[
 D\sum_{v\in V(M)}(\deg_M(v)-2)=2D(f-2),
\]
where \(f\) is the number of faces of \(M\). We show that each bounded face has weight at least \(2D\) and the exterior face has nonnegative weight. This gives a contradiction since \(M\) has \(f-1\) bounded faces.

There are two reasons why the lower bound on the face weights might require an infinite computation. A face of \(M\) can have arbitrarily many corners, and even one corner can contain arbitrarily many marks. We choose the weights so that any face with at least \(36\) corners satisfies the bound. For the second difficulty, the only unbounded patches are strips of triangles. On either side of a strip, the marks repeat with period three. In a noncrossing partition with at least two groups, two of the groups are intervals. Each interval contains six different labels, so it uses at most three successive marks of a strip on either side. We can therefore retain these two intervals after shortening every long strip. A comparison of the six label counts then excludes the remaining possibilities for all strip lengths at once.

\paragraph{Verification.}
The finite inequalities in Lemma~\ref{lem:certificate} require computation. The \repo{integer certificate and two verification programs} are separate from the \LaTeX{} source. Section~\ref{sec:check} describes the checks. The \guide{verification guide} gives the file format, exact arithmetic bounds and examples.

\section{Deleting the vertices over the apex}\label{sec:delete}

Write \(\lab=\{0,1,2,3,4,5\}\) for the vertex set of the octahedron. We call the three opposite pairs \(01,23,45\) the \emph{axes} and write \(a'\) for the other label on the axis of \(a\). We call a vertex of the cover a \emph{site} and its image its \emph{label}. A site whose label belongs to \(\lab\) is \emph{peripheral}. An edge to a site of label \(P\) is a \emph{spoke}.

Among all finite planar covers of \(K\) drawn on the sphere, choose one of minimum fold. Subject to this condition, maximize the number of triangular faces with three peripheral sites. Denote the resulting drawing by \(G\). Minimality implies that \(G\) is connected.

A connected finite cover of a 2-connected graph is 2-connected. To see this, take two edges incident with a site \(x\). Their images are distinct edges on a common simple cycle, since their other endpoints in the base graph can be joined after deleting the image of \(x\). The inverse image of this cycle is a disjoint union of cycles. The two edges at \(x\) belong to the same one and their other endpoints remain connected after deleting \(x\). Thus \(x\) is not a cut vertex. In particular, the facial boundaries in \(G\) are simple cycles.

\subsection{Changing a matching}\label{sec:switch}

We use the change of matching of Annor, Nikolayevsky and Payne~\cite[Section~3, Lemma~3]{annor25}. We maximize only the number of peripheral triangular faces. We include the argument for this choice.

\begin{lemma}\label{lem:switch}
No facial boundary of \(G\) projects to two or more turns around a triangle of the octahedron.
\end{lemma}

\begin{proof}
Suppose the boundary consists of the paths \(a_i b_i c_i a_{i+1}\) for \(i\) modulo \(m\), where \(m\ge2\) and subscripts distinguish sites of labels \(a,b,c\). Draw the edges \(b_i a_{i+1}\) inside the face, close to the pairwise disjoint paths \(b_i c_i a_{i+1}\), as in Figure~\ref{fig:switch}. Then delete all edges \(a_i b_i\). None of the new edges existed since the unique neighbor of \(b_i\) of label \(a\) was \(a_i\). The new edges preserve the covering property and give \(m\) new peripheral triangular faces. If the new cover were disconnected, a component would have smaller fold.

Each deletion destroys at most one peripheral triangular face. By maximality, every deleted edge had such a triangle on its other side, and the new drawing attains the same maximum. The argument applies to any of the three edge types in any extremal drawing. Hence every edge of a repeated facial triangle must have a peripheral triangle on its other side.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.87cm,y=.88cm,font=\small]
  \foreach \j in {0,...,6} \coordinate (v\j) at (\j,0);
  \foreach \j/\k/\r/\s/\i in {0/1/2/3/i,3/4/5/6/{i+1}}{
    \coordinate (z\j) at (\j+.50,-1.24);
    \coordinate (y\j) at (\j+1.50,-1.24);
    \fill[rust!10] (v\j)--(z\j)--(v\k)--cycle;
    \fill[ink!6] (v\k)--(y\j)--(v\r)--cycle;
    \draw[edge] (v\j)--(z\j)--(v\k)--(y\j)--(v\r);
    \draw[edge] (v\k)--(v\r)--(v\s);
    \draw[edge] (v\k)--(\k,-1.56) node[point]{} node[below=2pt] {\(P_{\i}\)};
    \draw[rust,line width=1.3pt,dashed] (v\j)--(v\k);
    \draw[port] (v\k)..controls +(.30,1.78) and +(-.30,1.78)..(v\s);
    \node[point] at (z\j){}; \node[below=2pt] at (z\j){\(z_{\i}\)};
    \node[point] at (y\j){}; \node[below=2pt] at (y\j){\(y_{\i}\)};
    \node[above right=1pt] at (v\j){\(a_{\i}\)};
    \node[above left=1pt] at (v\k){\(b_{\i}\)};
    \node[above=2pt] at (v\r){\(c_{\i}\)};
  }
  \node[above right=1pt] at (v6){\(a_{i+2}\)};
  \foreach \j in {0,...,6} \node[point] at (v\j){};
\end{tikzpicture}
\caption{Two steps of the change of matching. Replace the dashed edges \(a_i b_i\) by the curved edges \(b_i a_{i+1}\). The spoke at \(b_i\) remains next to \(b_i z_i\).}
\label{fig:switch}
\end{figure}

Let \(z_i\) be the third site of the triangle across \(a_i b_i\). Its label must be \(c'\), since \(a_i\) and \(b_i\) already have distinct neighbors \(c_{i-1}\) and \(c_i\) of label \(c\). The \(z_i\) are distinct, since a site of label \(c'\) has only one neighbor of label \(a\). None is on the original boundary. Similarly, the third site \(y_i\) across \(b_i c_i\) has label \(a'\). The cyclic order at \(b_i\) is therefore, up to reversal,
\[
 a_i,\quad c_i,\quad y_i,\quad P_i,\quad z_i,
\]
where \(P_i\) denotes its neighbor of label \(P\).

The edge to \(a_{i+1}\) replaces the edge to \(a_i\) in this order. At \(a_{i+1}\) the new edge to \(b_i\) replaces the edge to \(b_{i+1}\), next to the edge to \(z_{i+1}\). No edge changes at \(z_{i+1}\). Thus the new central face follows \(b_i a_{i+1} z_{i+1} b_{i+1}\) for every \(i\). It goes \(m\) times around \(bac'\). Across the edge \(b_i z_i\), the other face uses the spoke \(b_i P_i\) and so cannot be a peripheral triangle. This contradicts the property proved above for every extremal drawing.
\end{proof}

\subsection{Marks on the faces}

Delete all sites of label \(P\) and their spokes. Each component that remains is a 4-regular cover of the octahedron and is 2-connected. At every remaining site, mark the sector that contained its unique spoke.

Consider a component \(H\) by itself on the sphere. Let \(U\) be a face of \(H\). The other peripheral components in \(U\) together have the same number \(r\) of sites of each label in \(\lab\). If \(s\) sites of label \(P\) lie in \(U\), the boundary of \(U\) has exactly \(s-r\) marks of each label. Indeed, for each label these \(s\) sites send \(s\) spokes to sites of that label, and exactly \(r\) of the spokes end in the interior. In particular, a face missing any label has no marks. If a face has no marks, connectedness of \(G\) implies that its interior is empty. Every triangular face of \(H\) is therefore unmarked, and Lemma~\ref{lem:switch} applies to every unmarked face.

Choose a point at infinity and take a component \(H\) with no peripheral component in a bounded face. Such a component exists by repeatedly passing to a component in a bounded face. If there is another component, a path to it in \(G\) requires a mark on the exterior of \(H\). If \(H\) is the only component, place infinity in any face containing a mark. In both cases the exterior face is marked.

Each bounded face of \(H\) contains only sites of label \(P\) in its interior. If there are \(q\) such sites, their spokes partition the marked boundary sites into \(q\) groups of six. Each group uses all six labels. Different groups have disjoint sites, and no two groups have alternating sites on the boundary. Indeed, two paths in a disk joining alternating pairs of boundary points must intersect. Thus the partition is noncrossing. We impose no condition of this kind on the exterior.

\section{A plane multigraph of degrees three and four}\label{sec:map}

Call an edge of \(H\) \emph{bare} if neither incident face is triangular. Join two triangular faces when they share an edge. We refer to a connected component of this adjacency graph as a \emph{patch}. No site belongs to four triangular faces, since its marked sector is nontriangular. Two triangles cannot share two edges. They would occupy both sides of the same cycle, contrary to degree four.

\subsection{Patches of triangles}

Across an edge shared by two triangles, the two opposite sites have opposite labels on the unused axis. Indeed, both labels belong to this axis and they are distinct by local injectivity. The adjacency graph is bipartite, since moving to a neighboring triangle changes exactly one of the three choices of a label on its axis.

\begin{lemma}\label{lem:patch}
The adjacency graph of a patch is a claw with three leaves or a path of \(m\ge1\) triangles. Gluing the triangles only along their shared edges gives a disk. In the path case, the triangles in order are
\[
 v_i v_{i+1}v_{i+2},\qquad 0\le i<m,
\]
and the labels of \(v_0,\ldots,v_{m+1}\) follow the periodic sequence \(024135\), up to a permutation preserving the opposite pairs.
\end{lemma}

\begin{proof}
If a triangle has all three neighbors, its three sites already belong to three triangular faces each. Any extension across a remaining edge of a neighbor would give a fourth triangular face at one of these sites. Thus the patch is a claw.

Otherwise the patch is a path or a cycle. For a path of at least three triangles, order the first triangle so that the first two steps remove \(v_0\) and \(v_1\) in that order. The next step must remove \(v_2\), since it already belongs to three triangles. Continuing gives the claimed order. For one triangle use any order. For two, put the shared edge last in the first triangle. The labels at indices \(i\) and \(i+3\) are opposite, which gives the period. In a path or a claw, attaching each new triangle along one edge gives a disk. Different boundary occurrences of the disk may still refer to the same site of \(H\).

A cycle would have length \(m\ge4\). Associate with each triangle the common site of its two shared edges. These sites are distinct, since the two triples of consecutive faces centered at different triangles in the cycle together contain at least four faces. Each triangle consists of three successive such sites. Their labels again have period six, so \(6\mid m\). Each site has used all four incident edges, to the sites at index differences \(\pm1,\pm2\). By connectedness these sites form all of \(H\). The remaining sector at each site is between the two edges of index difference two. The two remaining facial walks therefore follow the even and the odd indices. Each uses only three labels, so neither can have a mark. This is impossible.
\end{proof}

\subsection{Separating the disks}\label{sec:split}

Call an incident half-edge a \emph{ray}. At a site of \(H\), put two consecutive rays in the same block whenever the sector between them is triangular, and take the blocks generated by these pairs. The mark prevents a closed run of triangular sectors. Each block of at least two rays is one occurrence on the boundary of a triangle disk. In fact, two successive triangles in such a block share a ray at the site, and exactly these identifications were made in forming the disk.

Call a block of two rays a \emph{tip} and one of three rays a \emph{shoulder}. Splitting a site separates two consecutive sets of rays onto two sites joined by a new edge. We do this inside a small disk around the site, preserving the order of the rays. The following table lists all cases.

\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}llX@{}}
\toprule
Triangular sectors & Block sizes & Operation\\
\midrule
None & \(1,1,1,1\) & Retain the site.\\
One & \(2,1,1\) & Split off the tip. Retain the site on the other side of the split.\\
Two consecutive & \(3,1\) & Keep the shoulder with its one bare edge.\\
Two separated & \(2,2\) & Separate the two tips by a split.\\
Three & \(4\) & Keep the occurrence on its disk.\\
\bottomrule
\end{tabularx}
\end{center}

After these splits all boundary occurrences of the triangle disks are distinct, including two tips of one patch that may originally have coincided. The triangular sectors and their shared edges have not changed. The disks are now pairwise disjoint embedded closed disks.

Contract each disk to a vertex. Call the vertices of the resulting map \emph{nodes}, its edges \emph{links}, and their ends at the nodes \emph{ports}. Each tip or shoulder gives one port. A four-ray block lies between ports and has just one remaining sector, which is marked. A single triangle and a claw have three tips each. A path of \(m\ge2\) triangles has tips \(v_0,v_{m+1}\) and shoulders \(v_1,v_m\). A retained site has degree three or four.

Splits preserve the complementary faces. Contracting a closed disk to a point removes its internal faces and leaves its complement homeomorphic to the complement of the new point. To see the effect on any other face, follow the boundary of a small neighborhood of the disk. Each part between successive incident links replaces the corresponding boundary arc of the disk. We record that arc, including the sites and their marks, at the new corner. Thus we can recover the original cyclic list of occurrences of every nontriangular face. We distinguish both ends of a loop and both sides of a link even when they belong to the same face.

\subsection{Unmarked quadrangles}\label{sec:squares}

Consider an unmarked face of \(H\) with no bare edge. At each site on its boundary, the triangles across the two incident boundary edges are distinct. Otherwise the face and a triangle would use the same two rays on opposite sides, forcing degree two. The two triangles have distinct third sites. If they had the same third site, the two triangles and the sector of the face would close the cyclic order with only three rays. The two triangles therefore occupy separated sectors. The fourth sector must contain the mark. Each of the two other sides of a triangle across the boundary has a boundary endpoint at which no triangular sector can be added. Hence every triangle across this face is isolated in the adjacency graph.

Suppose the face is a quadrangle. Every three consecutive labels on its boundary are distinct by local bijectivity. If the quadrangle used three axes, then after rotation its labels would be \(aba'c\), with \(a,b,c\) on different axes. The triangle across \(ab\) cannot have third label \(c\). At \(a\) the site of that label would be the one already on the quadrangle. The quadrangle and the triangle would use the same pair of rays on opposite sides, forcing degree two. The same argument applies to \(ba'\) at \(a'\). Both triangles would have third label \(c'\), impossible at \(b\). Thus the quadrangle has labels \(0213\) up to relabeling. The third labels of the four triangles alternate \(4,5,4,5\).

After the splits, four distinct triangle nodes surround this quadrangle, joined by the four links introduced at its boundary sites. Contract this cycle together with its disk face to one node of degree four. The four outer tips give its ports. Between successive ports is the corresponding marked occurrence of a boundary site. This construction allows identifications outside the disk. Two such quadrangles cannot use the same triangle. Their two sides of that triangle would meet at a site with two unmarked nontriangular sectors. Hence all these contractions can be made simultaneously.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.57cm,y=.57cm,font=\small]
  \foreach \j in {0,...,9} {
    \pgfmathsetmacro{\alt}{mod(\j,2)*2.05}
    \coordinate (v\j) at (\j,\alt);
  }
  \foreach \j [evaluate=\j as \a using int(\j+1),
               evaluate=\j as \b using int(\j+2)] in {0,...,7} {
    \ifodd\j \fill[ink!8] (v\j)--(v\a)--(v\b)--cycle;
    \else \fill[teal!10] (v\j)--(v\a)--(v\b)--cycle; \fi
    \draw[edge] (v\j)--(v\a)--(v\b)--cycle;
  }
  \draw[port] (v0)--++(-.8,0) (v1)--++(0,1.05)
              (v8)--++(0,-1.05) (v9)--++(.8,0);
  \foreach \j in {2,...,7}{
    \ifodd\j \node[marksite] at ($(v\j)+(0,.69)$){};
    \else \node[marksite] at ($(v\j)+(0,-.69)$){}; \fi
  }
  \foreach \j/\a in {0/0,1/2,2/4,3/1,4/3,5/5,6/0,7/2,8/4,9/1}
    \node[labelnode] at (v\j){\(\a\)};
  \node at (4.5,-2.13){Eight triangles};
  \begin{scope}[shift={(13.4,.87)}]
    \foreach \i in {0,...,5}{
      \ifodd\i
        \coordinate (c\i) at ({90+\i*60}:1.06);
        \node[marksite] at ({90+\i*60}:1.74){};
      \else
        \coordinate (c\i) at ({90+\i*60}:2.10);
        \draw[port] (c\i)--({90+\i*60}:2.88);
      \fi
    }
    \filldraw[edge,fill=teal!10] (c1)--(c3)--(c5)--cycle;
    \foreach \i/\j/\k in {5/0/1,1/2/3,3/4/5}
       \filldraw[edge,fill=ink!6] (c\i)--(c\j)--(c\k)--cycle;
    \foreach \i/\a in {0/5,1/2,2/1,3/4,4/3,5/0}
      \node[labelnode] at (c\i){\(\a\)};
    \node at (0,-3){Claw};
  \end{scope}
  \begin{scope}[shift={(19.4,1.07)}]
    \foreach \i in {0,...,7}{
      \ifodd\i
        \coordinate (c\i) at ({45+\i*45}:1.1);
        \node[marksite] at ({45+\i*45}:1.88){};
      \else
        \coordinate (c\i) at ({45+\i*45}:2.05);
        \draw[port] (c\i)--({45+\i*45}:2.96);
      \fi
    }
    \foreach \i/\j/\k in {7/0/1,1/2/3,3/4/5,5/6/7}
       \filldraw[edge,fill=ink!7] (c\i)--(c\j)--(c\k)--cycle;
    \foreach \i/\a in {0/4,1/2,2/5,3/1,4/4,5/3,6/5,7/0}
      \node[labelnode] at (c\i){\(\a\)};
    \node at (0,-3.2){Quadrangle};
  \end{scope}
\end{tikzpicture}
\caption{Three disks before contraction. The short thick lines indicate ports. Dots outside the disks indicate forced marks. The two long sides of the first disk follow the even and odd indices of the sequence in Lemma~\ref{lem:patch}.}
\label{fig:disks}
\end{figure}

Let \(M\) be the resulting connected plane multigraph. See Figure~\ref{fig:disks}. Its exterior survives since it is marked. Every surviving face retains its original cyclic list of occurrences. We will use two facts about a surviving unmarked face.
\begin{enumerate}[label=(\roman*)]
\item\label{item:four}
Some four consecutive sites have distinct labels. Otherwise, since any three consecutive labels are distinct, every fourth label would equal the first in its window. The original face would be a triangle or would contradict Lemma~\ref{lem:switch}.
\item\label{item:five}
If the face has no bare edge, its original length is at least five. The triangles across its edges are isolated, as proved above. None could have been used in a quadrangle contraction, since this would require a second unmarked sector at a boundary site. The face in \(M\) thus runs between single-triangle nodes on links joining split tips, with one original site per corner.
\end{enumerate}

\section{Recording a face}\label{sec:records}

Orient the sphere. Read each node disk counterclockwise and follow each face in the direction that puts the face on the right. A face walk alternates between a corner, from one port of a disk to the next, and a crossing of a link. The two sides of each link cross it in opposite directions.

\subsection{Ports and corner words}\label{sec:ports}

A port record consists of a type, the site label, a bit, and the ordered list of labels at the other ends of certain rays. At a boundary occurrence of a triangle disk write \(A^+\) for the ray to the next occurrence and \(A^-\) for the ray to the preceding occurrence. The counterclockwise run from \(A^+\) to \(A^-\) is the triangle block. For types \(d,s\) a bit of one indicates that the face arriving at the port is marked at that site. All other bits are zero.

\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\linewidth}{@{}cXl@{}}
\toprule
Type & Port & Rays in order\\
\midrule
\(b\)& Bare edge at a retained site & The bare edge\\
\(t\)& Pair split off at a retained site & The pair in cyclic order\\
\(l\)& Tip joined to a retained site & \(A^+,A^-\)\\
\(d\)& Tip joined to another tip & \(A^+,A^-\)\\
\(s\)& Shoulder & \(A^+\), middle ray, \(A^-\)\\
\bottomrule
\end{tabularx}
\end{center}

At a retained site, read the four original rays starting just after the marked sector. Their labels form a permutation of the four neighbors of the site label in the octahedron. Keep all four rays separate or group one consecutive pair on different axes into a \(t\) port. The mark rules out grouping the last ray with the first. At a disk, the triangles determine the ray lists. Independently at each tip use \(l\), or \(d\) with either bit. At a shoulder use \(s\) with either bit.

The following pairs of ports are compatible, with both ends expressed in the same labels.
\begin{itemize}
\item For two ports in \(\{b,s\}\), the bare neighbor at each end must have the label of the other end. At \(s\) the bare neighbor is the missing fourth peripheral neighbor.
\item For \(t,l\), the site labels and the ordered pairs of ray labels agree.
\item For \(d,d\), the site labels agree, the ray pairs partition the four peripheral neighbors, and the bits sum to one.
\end{itemize}

We assign a word of labels, some marked, to each corner. At a retained site the word is its own label with the mark of the sector. At a disk take the interior sites on the exposed arc between the two ports, in order. All these sites are marked. Include the starting site at the beginning if the starting port is \(s\), with the complement of its bit. Include the ending site at the end if the ending port is \(s\) or \(d\), with its bit. The word may be empty.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.53cm,y=.53cm,font=\small]
  \foreach \x/\sig/\a/\up/\down in {0/-1/A/+/- , 0/1/B/-/+, 7/-1/A/+/- , 9.6/1/B/-/+, 17.7/-1/A/+/-}{
    \coordinate (p) at (\x,0);
    \coordinate (q) at (\x+1.8*\sig,1.72);
    \coordinate (r) at (\x+1.8*\sig,-1.72);
    \ifnum\sig<0 \fill[teal!10] (p)--(q)--(r)--cycle;
    \else \fill[ink!7] (p)--(q)--(r)--cycle; \fi
    \draw[edge] (r)--(p)--(q);
    \ifdim\x pt<16pt \draw[edge] (q)--(r); \fi
    \node[point] at (p){}; \node[point] at (q){}; \node[point] at (r){};
    \node[above=1pt] at (q){\(\a^{\up}\)};
    \node[below=1pt] at (r){\(\a^{\down}\)};
  }
  \node[above=4pt] at (0,0){\(x\)};
  \node[marksite] at (0,-.8){};
  \draw[edge] (7,0)--(9.6,0);
  \draw[direction] (9.35,.6)--(7.25,.6);
  \draw[direction] (7.25,-.6)--(9.35,-.6);
  \node[above=6pt] at (7,0){\(x\)};
  \node[below=6pt] at (9.6,0){\(x\)};
  \node[marksite] at (7,-.85){};
  \draw[edge] (17.7,0)--(15.9,0) node[point]{} node[left=2pt]{\(e\)};
  \draw[port] (17.7,0)--(20.15,0) node[point]{} node[right=2pt]{\(u\)};
  \node[above=4pt] at (17.7,0){\(x\)};
  \node[marksite] at (17.7,-.8){};
  \node at (0,-3.45){Two tips};
  \node at (8.3,-3.45){After the split};
  \node at (17.7,-3.45){A shoulder};
\end{tikzpicture}
\caption{The dots in the first two drawings indicate the same marked sector before and after the split. The arrows give the directions of the two face walks. At the shoulder the spare ray \(u\) separates the two remaining sectors.}
\label{fig:ports}
\end{figure}

\begin{lemma}\label{lem:words}
Every link of \(M\) has compatible ports. Reading the corner words in cyclic order gives the original boundary with all its marks.
\end{lemma}

\begin{proof}
At a single triangular sector the two rays in the original rotation have order \(A^+,A^-\), giving the ordered equality at \(t,l\). The retained site records its own sectors. At a split between two tips the original rotation was \((A^+,A^-,B^+,B^-)\), as in Figure~\ref{fig:ports}. A face arriving at \(A^-\) uses the sector to \(B^+\). The other face uses the sector from \(B^-\) to \(A^+\). Exactly one sector is marked. Both occurrences are recorded once, on arrival and before crossing the split link. At a shoulder the rotation is \((A^+,e,A^-,u)\), with \(e\) the middle ray and \(u\) the spare ray. The sectors beside \(u\) have complementary marks. A four-ray block has just its marked sector available. Finally, the four marked occurrences of a contracted quadrangle lie between successive ports in their original order. This accounts for all occurrences.
\end{proof}

\subsection{Long strips}\label{sec:strips}

Call a path of triangles a \emph{strip}. For \(m\ge2\) its exposed boundary visits the even indices in increasing order and then the odd indices in decreasing order, or the reverse. We call the two arcs that follow steps of two between ports the \emph{banks}. The other two corners join neighboring indices at the ends.

Use a separate strip for each \(1\le m\le7\). For \(m\ge8\) write uniquely
\[
 m=b+2r+6t,\qquad b\in\{8,9\},\qquad r\in\{0,1,2\},\qquad t\ge0.
\]
Use a template of length \(b\), with one parameter
\[
 z=\begin{cases}r&\text{if }t=0,\\ r+3&\text{if }t>0.\end{cases}
\]
Both banks have the same \(z\) at a node. The distinction between \(t=0\) and \(t>0\) lets us retain enough marks on a long bank to test two intervals simultaneously.

Write \(L_i\) for the label of \(v_i\). The interior sites of the banks are the even and odd parts of \(\{2,\ldots,m-1\}\). They are all marked. A marked endpoint, when present in the word, continues the same sequence of index steps of two. By Lemma~\ref{lem:patch}, the marks on each bank repeat with period three, one label on each axis. Each bank has at least three interior sites when \(m=b\).

Increasing \(m\) by two adds one interior site to each bank. It fixes the left end and changes the labels at the right end by the permutation \(L_i\mapsto L_{i+2}\), which preserves opposite pairs since \(L_{i+3}=L_i'\). Hence an end corner, in its own coordinates, is unchanged. Increasing \(m\) by six leaves both ends unchanged in the original coordinates. It inserts a full period on each bank. These observations hold in either boundary direction.

For a bank, take the subsequence of marked letters at length \(b+2r\). If \(z\ge3\), append one copy of its last three letters. Call the resulting list the \emph{fixed list}. When \(z<3\) it is the actual list of marks. When \(z\ge3\) the actual list is obtained by appending \(t-1\) further copies of the last triple. This description concerns only the marks. We need the positions of unmarked letters only on a face with no marks, which cannot contain a long bank.

\subsection{Rooted disks and changes of labels}\label{sec:frames}

Let \(\Gamma\) be the group of \(48\) permutations of \(\lab\) that preserve the set of three axes. We regard a retained site as a small disk as well. Root a disk by choosing its first port. List its ports in positive order, recording after each port the gap before the next port. At a patch the gap consists of the interior letters of the exposed arc, without the two ports. At a retained site the gap is the one-letter word with the sector's mark. The gaps are part of the data, since the port records alone need not specify the two banks.

For each port read its site label, its ray labels in order and then its gap. Assign \(0\) to the first label and \(1\) to its opposite, then \(2,3\) to the labels of the next new axis in the same way and \(4,5\) to the last. Each list uses all three axes, so this normalization determines a unique relabeling. Include all roots and both orientations of each patch, reversing the ray lists and complementing the \(d,s\) bits on reflection. The retained-site rotations already include both orientations.

A rooted type \(i\) consists of a disk kind and the normalized list for its base length. Its successor \(i^+\) is obtained by rotating through one port and normalizing again. For a long strip keep the same port choices when taking any of the six variants \(m=b+2z\). In constructing the catalog we check that equal base types have identical normalized variants, that changing the root commutes with taking a variant, and that the first port record stays the same. The last fact also follows since a tip or a shoulder already uses all three axes in its site and rays. Further periods leave the end records unchanged by Section~\ref{sec:strips}.

For an actual port \(a\), let \(P_a\in\Gamma\) take its normalized labels to the original labels. If \(a\) has type \(i\) and \(b\) is the next port at its node, the change of coordinates
\[
 E_{i,z}=P_a^{-1}P_b
\]
takes the coordinates at \(b\) to those at \(a\). It is the inverse of the relabeling used to normalize the rotated list. At a long bank it may depend on \(r\). For all other corners there is just one word and change of coordinates. The end records and the words of marks for further periods follow from Section~\ref{sec:strips}.

A directed link record \(L=(j,k,g)\) consists of the rooted types at its two ends and \(g\in\Gamma\) for which the first port of \(j\) is compatible with the first port of \(k\) relabeled by \(g\). Write \(\bar L=(k,j,g^{-1})\) for its reverse. On an actual link from \(b\) to \(c\) take \(g=P_b^{-1}P_c\).

\begin{lemma}\label{lem:frame}
Read each corner's letters in the current coordinates, then multiply the current permutation on the right by \(E_{i,z}\) and then by \(g\) for the following link. All the letters on a face are then expressed in one common coordinate system. The product of the changes around the face is the identity.
\end{lemma}

\begin{proof}
Starting with \(P_a\) gives \(P_b\) and then \(P_c\). On completing the face walk we return to the same incidence \(a\), including when the walk visits a node more than once. Starting with the identity instead simply relabels the entire word by \(P_a^{-1}\).
\end{proof}

\section{Weights at nodes and faces}\label{sec:weights}

Euler's formula for a connected plane graph with \(f\) faces gives
\[
 \sum_v(\deg(v)-2)=2|E|-2|V|=2(f-2).
\]
Suppose we divide the \(d-2\) units at each node of degree \(d\) equally among its corners. A face with five corners, all at nodes of degree three, would receive only \(5/3\) units. We need two units per bounded face. We allow the weight at a corner to depend on the links on both sides. The two ends of each link also contribute weight to its two sides.

\subsection{Choosing colors at the ports}

For each rooted type \(i\) take a finite collection of nonempty lists of colors. All lists are disjoint, also for different types. The colors are indices into the weight tables. They are unrelated to the six labels of the octahedron.

A directed link record \(L=(i,j,g)\) specifies one list \(u(L)\) of type \(i\) at its first end. At the other end we use \(u(\bar L)\). This assigns one list to every port of \(M\). For every list \(u\) of type \(i\) and every list \(v\) of type \(i^+\), specify a color
\[
 s(u,v)\in u.
\]
If a port with list \(u\) is followed at its node by a port with list \(v\), give the first port color \(s(u,v)\). Thus all port colors are determined at once. For example, the three lists \(u,v,w\) in order at a node of degree three give the colors \(s(u,v),s(v,w),s(w,u)\).

For a corner between the ports of lists \(u,v\), the first color \(x=s(u,v)\) is known. The second color depends on the next list at the node. In testing a single face we allow \emph{every} \(y\in v\) as the second color. This includes the actual choice and lets us follow the face without knowing the rest of the node.

\subsection{The inequalities}

The certificate specifies three kinds of nonnegative integer weights.
\begin{itemize}
\item A port of color \(y\) has weight \(b(y)\).
\item A corner as above with colors \(x,y\) has weight \(\alpha_z(x,y)\). Only the banks of a long strip have six entries. Elsewhere write \(\alpha_0(x,y)\) for the single entry.
\item The side of \(L\) crossed from \(y\in u(L)\) to \(w\in u(\bar L)\) has weight \(\lambda_L(y,w)\).
\end{itemize}
Each corner occurs once at a node and once on a face. For a node \(Q\) of degree \(d\) and a face \(U\), put
\begin{align*}
 B(Q)&=\sum_{j=1}^d \bigl(\alpha_z(x_j,x_{j+1})+b(x_{j+1})\bigr),\\
 A(U)&=\sum_j \bigl(\alpha_{z_j}(x_j,y_j)+\lambda_{L_j}(y_j,x_{j+1})\bigr).
\end{align*}
Here \(x_j\) refers to the starting port of the \(j\)-th corner in each sum. The first sum follows the port colors in order around \(Q\), using one common parameter \(z\) at a long strip. The second follows the boundary of \(U\), with \(x_j,y_j\) the first and last colors of its \(j\)-th corner and \(L_j\) the link that follows. Indices are cyclic in each sum. We use the single entry at every corner other than a long bank, regardless of the parameter at the node.

\begin{lemma}\label{lem:sum}
Suppose that for every directed link record and every pair of colors in its two lists,
\begin{equation}\label{eq:link}
 \lambda_L(y,w)+\lambda_{\bar L}(w,y)\le b(y)+b(w).
\end{equation}
Then \(\sum_U A(U)\le\sum_Q B(Q)\).
\end{lemma}

\begin{proof}
Sum~\eqref{eq:link} once per link, with the actual colors of its ends. The two sides use opposite directions. Add the corner weights to both sums. This counts both ends of a loop and both sides of a bridge.
\end{proof}

Put \(D=1\,610\,612\,736\) and \(C=2D\).

\begin{lemma}[Integer certificate]\label{lem:certificate}
For the catalog of Section~\ref{sec:records}, the lists, choices and weights in the certificate have the following properties.
\begin{enumerate}[label=(\roman*)]
\item All weights are nonnegative, \(36\alpha_z(x,y)\ge C\) for every corner entry, and~\eqref{eq:link} holds.
\item For every assignment of lists around a node \(Q\), and every common choice of its strip parameter, \(B(Q)\le(\deg_M(Q)-2)D\).
\item Every bounded face of \(M\) has \(A(U)\ge C\).
\end{enumerate}
\end{lemma}

We prove Lemma~\ref{lem:certificate} in Sections~\ref{sec:walks} and~\ref{sec:check}. We first show how it completes the proof.

\begin{proof}[Proof of Theorem~\ref{thm:oct} assuming Lemma~\ref{lem:certificate}]
Let \(v,e,f\) be the numbers of nodes, links and faces of \(M\). The exterior face has nonnegative weight. Lemmas~\ref{lem:sum} and~\ref{lem:certificate} give
\[
 2D(f-1)\le\sum_U A(U)\le\sum_Q B(Q)
 \le D(2e-2v)=2D(f-2),
\]
a contradiction.
\end{proof}

\section{Face walks of arbitrary length}\label{sec:walks}

We reduce part~(iii) of Lemma~\ref{lem:certificate} to three finite tests. In these tests we allow a face to choose the parameter \(z\) separately at each bank it visits. This includes the choice made by every actual strip, even when both its banks occur on one face.

\subsection{A weighted directed graph}

Make two copies of each color \(x\), denoted by \(x^-\) and \(x^+\). The next step from \(x^-\) follows a corner, and the next step from \(x^+\) crosses a link. Form a graph \(W\) with the following arcs.
\begin{itemize}
\item For lists \(u,v\) at successive types \(i,i^+\), put \(x=s(u,v)\). For every \(y\in v\) include \(x^-\to y^+\) with weight \(\alpha_z(x,y)\), the word of the corner and the change \(E_{i,z}\). At a long bank include all six choices of \(z\).
\item For \(L=(j,k,g)\), \(y\in u(L)\) and \(w\in u(\bar L)\), include \(y^+\to w^-\) with weight \(\lambda_L(y,w)\) and change \(g\). The link contributes no letters.
\end{itemize}
Parallel arcs retain their separate data. By Lemmas~\ref{lem:words} and~\ref{lem:frame}, a face \(U\) gives a closed walk of weight \(A(U)\) in \(W\), with product of changes equal to the identity. In recording the marks we use the fixed lists of Section~\ref{sec:strips}. We account for any additional periods below.

By part~(i) of Lemma~\ref{lem:certificate}, every walk of weight less than \(C\) has at most \(35\) corner steps. We need only check such walks. They may repeat vertices and arcs. This places no bound on the number of original sites in one corner.

The identity condition is essential. For example, the \guide{verification guide} gives a closed walk of five corners with unmarked word \(25340\). Its weight is \(3\,047\,415\,682<C\). The final permutation fixes \(0\) and \(1\) but exchanges \(2\) with \(3\) and \(4\) with \(5\). By Lemma~\ref{lem:frame} the walk cannot come from a face.

\subsection{Two intervals of marks}

Read the marks on a face in cyclic order, omitting all unmarked letters. An interval can cross the position where we start writing this cyclic sequence.

\begin{lemma}\label{lem:interval}
A noncrossing partition of a cyclic sequence into at least two groups has two distinct groups that are intervals.
\end{lemma}

\begin{proof}
Fix one group. Each other group lies entirely in one gap between successive members of the fixed group. In any nonempty gap, read linearly, choose a group with shortest span from first to last member. A member of a different group within that span would force the whole different group into a shorter gap by noncrossing. Thus the chosen group is an interval. If at least two gaps are nonempty, take one such interval in each of two gaps. If only one gap is nonempty, the fixed group is itself an interval around the other side.
\end{proof}

For \(q\ge2\), choose two interval groups of the marks on the face. Each consists of six distinct labels. The marks in any one corner have at most three different labels. For a strip this follows from the steps of two in Lemma~\ref{lem:patch}, and the other disks have at most two marks per corner.

Each chosen interval meets a corner in at most three consecutive marks. Indeed, if the interval left the corner and returned to it around the circle, the entire other interval would lie inside that corner. For the same reason the two intervals finish in different corners. A corner with \(z\ge3\) has at least six marks even in its fixed list. A chosen interval can use only a prefix or a suffix of the list, of length at most three. The first and last three marks are unchanged on deleting further periods, and the two parts are still disjoint. Thus the fixed lists contain both intervals in the same order.

For example, consider the two mark lists \((024)^q\) and \((135)^q\) in common coordinates, where \(q\ge2\). Pair the \(j\)-th triple of the first list with the \((q+1-j)\)-th triple of the second. This is a noncrossing partition. Its two extreme groups are intervals across the two joins. Each list finishes one interval on its first triple and starts the other on its last triple.

\subsection{A necessary inequality for every extension}\label{sec:pair}

Let \(c_a\) be the number of times label \(a\) occurs in the fixed lists of a walk, with all labels in the same coordinates. Put \(N=\sum_{a\in\lab}c_a\). For each occurrence of a bank with \(z\ge3\), record the set of labels of its last triple. These are precisely the triples available for further repetition in the test.

\begin{lemma}\label{lem:pair}
If the fixed lists can be extended to have equal counts of the six labels, then
\begin{equation}\label{eq:pair}
 3(c_a+c_b)\le N
\end{equation}
for each pair of distinct labels \(\{a,b\}\) that meets every available triple.
\end{lemma}

\begin{proof}
Inserting an available triple increases \(N\) by three and \(c_a+c_b\) by at least one. Thus \(3(c_a+c_b)-N\) cannot decrease. When the six counts are equal this difference is zero.
\end{proof}

We test at most fifteen pairs, including all fifteen if no triple is available. A violation rules out every choice of additional periods. We only need necessity, so we may even allow the two banks of the same strip to receive different numbers of further periods.

\subsection{The three tests}\label{sec:rules}

Attach a subset \(S\subseteq\lab\) to the current vertex of \(W\). At a corner, read the letters in the starting coordinates of the corner. After each step with change \(g\), replace the updated set \(S\) by \(g^{-1}(S)\) to express it in the new coordinates. This also applies to link steps. We distinguish certain steps, called \emph{closing steps}, to specify where a walk can start and finish.

\paragraph{No apex.}
Use only corners with no marks. Accumulate the set of labels seen. Once it has size at least four, replace it by \(\lab\) and keep it full. When the set is already full, we may take a closing step at a bare crossing or at a corner between two \(d\) ports. The closing step clears the set. Require one such step, taken last.

If there is a bare edge, take its crossing last. The four distinct labels from Section~\ref{sec:squares} have then been read. Otherwise every corner is between two \(d\) ports and gives one letter. Start at four consecutive distinct letters. At least one more corner remains, so the last one can be the closing step.

\paragraph{One apex.}
Read only the marks. Each must be new in \(S\). Add it to \(S\), and when all six labels have been read, clear \(S\) and designate this as a closing step. Require one closing step, with the sixth letter at the end of the corner's list. Any marked corner can be taken last. All marks are distinct, so a bank with more than three marks is impossible in this case.

\paragraph{At least two apexes.}
Apply the same rule to the marks, allowing a letter to be skipped whenever \(S\) is empty. A closing step can now finish its group anywhere in a corner. Continue reading the rest of that corner. Require exactly two closing steps and test~\eqref{eq:pair} on the entire walk, counting the skipped marks as well.

Select the two intervals given by Lemma~\ref{lem:interval} and skip all marks outside them. A closing step may also start the other interval. Hence the set at the end of that step can be nonempty, as in the two-list example above. No step can finish two groups, since the second group would then lie entirely in one corner.

In all cases start just after a closing step and finish with that step after one circuit, returning to the same vertex of \(W\) and the same set \(S\). Require the product of all changes to be the identity. For the last case either of the two closing steps may specify the start. The sets before and after the cut are well defined by the chosen intervals on the circle. By the preceding arguments, every bounded face of weight less than \(C\) would pass the corresponding test.

\section{Verification of the inequalities}\label{sec:check}

We give the details of the computation proving Lemma~\ref{lem:certificate}. Both programs start with the same integer table and construct the disks, links and possible face walks separately. All comparisons use integers.

\subsection{The local inequalities}

For the retained sites, fix label zero and enumerate the permutations and possible pairs of rays from Section~\ref{sec:ports}. For the strips, take the orders of Section~\ref{sec:strips}. For the claw the tips in order are \(5,1,3\), followed respectively by the intervening sites \(2,4,0\). For the quadrangle use tips \(4,5,4,5\) and intervening sites \(2,1,3,0\), as in Figure~\ref{fig:disks}. Include the port choices, orientations and roots from Section~\ref{sec:frames} and normalize. This gives \(1\,245\) rooted types. For each pair of types try all \(48\) permutations for the change of coordinates across a link. The compatibility rules give \(841\,392\) directed link records.

The certificate has \(25\,069\) lists containing \(35\,230\) colors in total. There are \(926\,880\) choices \(s(u,v)\). The programs check the ranges of the indices and all the inequalities in part~(i) directly. The smallest corner weight is \(89\,478\,486=\lceil C/36\rceil\). All \(1\,086\,557\) directed choices of a link and its two colors satisfy~\eqref{eq:link}.

For part~(ii), choose one root in each orbit of the successor operation. There are \(346\) orbits. For a node of degree \(d\), enumerate all choices of its \(d\) lists, including independent choices at different occurrences of the same rooted type. For each assignment and each common parameter \(z\), the selector gives all \(d\) colors. Compute \(B(Q)\) and compare it with \((d-2)D\). One program evaluates each of these sums. The counts include the choice of \(z\).
\begin{center}
\begin{tabular}{@{}crr@{}}
\toprule
Degree & Assignments & Equality in the bound\\
\midrule
3 & \(5\,825\,661\) & \(31\,173\)\\
4 & \(2\,343\,210\,493\) & \(100\,742\)\\
\bottomrule
\end{tabular}
\end{center}
No sum exceeds the bound.

The other program computes the maximum by fixing the first color and following \(d\) corners. For every possible next color \(y\), retain the maximum of the preceding value at \(x\) plus \(\alpha_z(x,y)+b(y)\), over all allowed predecessors \(x\). After exactly \(d\) steps test the return to the first color. Each cyclic choice of lists gives one such path. Conversely, the colors on a returning path determine their lists, and each step requires that its first color be the prescribed choice for those two lists. This computes the same maximum even if the orbit has fewer than \(d\) elements.

\subsection{The face inequalities}

The graph \(W\) has \(70\,460\) vertices, \(2\,912\,340\) corner arcs counting the different parameters, and \(1\,086\,557\) link arcs. We describe how to search it without listing all walks of up to \(35\) corners.

\paragraph{Adding the subsets.}
For each of the three cases of Section~\ref{sec:rules}, combine vertices of \(W\) with the subsets \(S\) in that test. For each arc, form all allowed transitions of \(S\), recording whether the step is closing. If the test requires \(h\) closing steps, use layers \(0,\ldots,h\). A closing step increases the layer by one. Other steps stay in the same layer, and the last layer has no exits. For each vertex and subset \(s\) that can occur just after a closing step, pair \((s,0)\) with \((s,h)\). We seek a path of weight less than \(C\) between the two members of one pair, subject to the permutation and count conditions.

\paragraph{Distance bounds.}
For a collection of pairs, let \(f(u)\) be the minimum distance from any of their starts to \(u\) and \(b(v)\) the minimum distance from \(v\) to any of their goals. For now ignore the permutation product and the counts \(c_a\). Use \(C\) for all distances at least \(C\), including infinite distances. To compute \(f\), start with zero at the starts and \(C\) elsewhere. Scan the steps \(u\to v\) of weight \(w\), replacing \(f(v)\) by \(\min\{f(v),f(u)+w\}\), and repeat until there is no change. Every change strictly decreases a nonnegative integer. At termination the step inequalities give a lower bound on the weight of every path to \(v\). Reversing the steps gives the bound from \(v\) to the goals.

Discard a step if
\begin{equation}\label{eq:bound}
 f(u)+w+b(v)\ge C.
\end{equation}
Also discard a pair if the distance from its start to all goals, or from all starts to its goal, is at least \(C\). Every path of weight less than \(C\) between the two members of any pair survives.

\paragraph{Choice of starting position.}
When \(h=1\) and the face is unmarked, give priority to a bare crossing as last step. When \(q=1\), give priority to a corner with the largest number of marks. Break ties among the preferred steps by the index of their target in \(W\). All remaining steps have the same lowest priority. The choices in Section~\ref{sec:rules} show that a true face can put a step of highest priority last. For an unmarked face with no bare edge all priorities are equal. The target of a crossing determines whether it is bare. The target of a corner determines the preceding rooted type, since the successor map is a permutation. With one apex, a long bank can use only \(z=0\), since all other variants repeat a mark. The program also checks that the priority is determined by the target. Thus, for a collection of pairs, we may omit steps whose priority exceeds that of all their goals.

When \(h=2\), we impose no priority. Either closing step may be last. In the initial distance calculation, before restricting the start, the two rotations of a true face place each step in each of its two possible layers. Thus if either copy fails~\eqref{eq:bound}, we may discard both. The two closing steps divide the walk into two segments, each ending with a closing step. At least one segment has weight less than \(D\). Choose that segment first. In layer zero we may therefore also apply the distance test with threshold \(D\) and goals just after the first closing step, or simply discard a prefix of weight at least \(D\) up to and including that step.

\paragraph{Testing one pair.}
Bisect the remaining list of pairs. Give both halves all remaining steps and repeat the distance tests on each half. In these later tests each layer copy is considered separately. At a single pair follow every remaining path from the start, discarding a prefix of weight \(a\) at \(v\) whenever \(a+b(v)\ge C\). The search has finite depth by the bound on the number of corners.

Multiply the changes of coordinates along the path, starting with the identity. For the last case, count all fixed marks in the starting coordinates and keep the set of pairs that still meet every available triple seen so far. At the prescribed goal, test the identity product and, in the last case, inequality~\eqref{eq:pair} for all remaining pairs.

For a fixed pair of endpoints, two prefixes admit the same continuations when their current vertex, subset, layer, permutation, six counts and set of remaining pairs agree. The counts and label pairs may be omitted in the first two cases. Discard a prefix if a previously seen prefix with these same data has no greater weight. The restriction on the first segment is preserved, since either both prefixes are in layer zero or both already satisfy the restriction. If an earlier prefix is on the current path, the intervening closed subwalk may simply be deleted.

\subsection{Results}\label{sec:results}

The following table gives the sizes after the initial distance tests and the numbers of endpoint pairs sent to the final search. The latter counts depend on the order of bisection.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Interior apex sites & Vertices & Steps & Pairs & Pairs searched\\
\midrule
None & \(128\,544\) & \(1\,526\,275\) & \(3\,201\) & \(2\,003\)\\
One & \(2\,001\,654\) & \(16\,010\,311\) & \(19\,543\) & \(10\,742\)\\
At least two & \(833\,172\) & \(10\,316\,319\) & \(14\,463\) & \(7\,899\)\\
\bottomrule
\end{tabular}
\end{center}

In the first two cases no path reached its prescribed goal below \(C\) with identity product. In the last case the recorded run tested \(6\,649\,620\) such returns. Every one violated~\eqref{eq:pair} for at least one pair. This count is of paths reaching the final comparison, and can depend on the order in which equal prefixes are encountered. The conclusion is that no bounded face can have weight less than \(C\). This proves part~(iii) of Lemma~\ref{lem:certificate}, completing the proofs of Theorems~\ref{thm:oct} and~\ref{thm:negami}.

\paragraph{Reproduction.}
The proof uses revision \repo{\texttt{e5c63b139a14}} of the GitHub repository
\begin{center}
\repo{\texttt{github.com/rishigajjala/negami-planar-cover}}.
\end{center}
Use a little-endian machine, Python~3.9 or later and a C++20 compiler. From the repository root run
\begin{center}
\texttt{python3 -B colors/verify.py}
\end{center}
The program reconstructs the catalog, checks the SHA-256 digests, reads the integer data and checks all three parts of Lemma~\ref{lem:certificate}. For a second check, run \texttt{python3 -B alternative/verify.py}. This program evaluates each node assignment directly. It divides the faces into six cases and uses different distance bounds. The \guide{verification guide} describes both programs.

To find the entries we alternated fitting weights with adding violated inequalities. We refined the choices at the ports and combined the auxiliary weights at the link ends into the color tables. Verification uses only the final integers.

\paragraph{Formal verification.}
The \leanrepo{Lean formalization} proves Theorem~\ref{thm:oct} for every finite simple graph with a covering map to \(\oct\). It rules out both a drawing by continuous curves in the plane and a continuous injection of the geometric realization into \(\mathbb R^2\). The proof derives the contradiction from a fixed set of numerical tests and checks them in Lean using the same integer table. The \(17\) uses of \texttt{native\_decide} rely on the compiler and runtime. The deduction of Theorem~\ref{thm:negami} from Theorem~\ref{thm:oct} uses the published reduction cited in Section~\ref{sec:intro}.

\paragraph{Acknowledgments.}
The author thanks Dimitrios M.~Thilikos for introducing him to the conjecture.
OpenAI's ChatGPT and Codex were used to develop the proofs and prepare the manuscript.

\end{document}